\documentclass[11pt]{amsart}
\usepackage[hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,booktabs,microtype,xcolor,xurl,tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={The Subtraction in Euclid XI.35 Is False in General},pdfauthor={C. M. Hong}}
\usetikzlibrary{arrows.meta}
\colorlet{ink}{black}
\colorlet{sea}{black!68}
\colorlet{rust}{black}
\newtheorem{thm}{Theorem}
\newcommand{\minor}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\om}{\Omega}

\newcommand{\tm}[1]{\texttt{#1}}
\newcommand{\tusi}{al-\d{T}\=us\={\i}}
\newcommand{\pseudo}{Pseudo-\d{T}\=us\={\i}}
\newcommand{\link}[2]{\href{#1}{#2}}
\title[The subtraction in Euclid XI.35]{The Subtraction in Euclid XI.35 Is False in General}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026}\thanks{Zenodo DOI \href{https://doi.org/10.5281/zenodo.25693394}{10.5281/zenodo.25693394}}
\begin{document}
\begin{abstract}
In the proof of Proposition XI.35 of the \emph{Elements}, Euclid takes $\angle BCK$ to be the angle left after subtracting $\angle ACB$ from a right angle, without stating the required order of the rays. We show that this subtraction is false in general. Even when all three face angles are acute and both perpendicular feet lie on the forward rays, the purported remainder can exceed the entire right angle. In our example,
\[
 \angle BCK=\frac{\pi}{2}+\arctan\frac{8}{19}\approx112.83^\circ.
\]
At $B$ the angle to be subtracted is itself obtuse. The conclusion of XI.35 remains true. The same choice of side in XI.26 can lead in XI.27 to dissimilar parallelepipeds of equal volume. When both placements have acute face angles, the sharp supremum of the ratio of their solid angles is $\sqrt2$. We verify the counterexample and the sharp bound in Lean~4.
\end{abstract}
\maketitle
\section{An obtuse remainder}
In XI.35 two equal plane angles have vertices $A,D$. Each vertex carries an elevated ray making prescribed angles with the sides. Euclid proves that the two rays have equal inclinations to their planes. He projects $G$ on the first ray and $M$ on the second to $L,N$, then takes $H$ on $AG$ with $AH=DM$ and projects $H$ to $K$. The feet of $K$ on the base lines are $B,C$ and those of $N$ are $E,F$.

After matching the triangles $ABC$ and $DEF$, Euclid compares the remaining angles at $C,F$ and, for the same reason, at $B,E$~\cite{b1,b2}. These comparisons lead to $KC=NF$, then $AK=DN$, and finally equal inclinations. Heath's complementary-angle reading of the first comparison requires
\begin{equation}
 \angle BCK = \tfrac{\pi}{2}-\angle ACB.
\end{equation}
This identity assumes that $CB$ lies inside the right angle $ACK$.

Take $A$ as origin in $z=0$, with $AC$ along $(1,0,0)$ and $AB$ along $(3,4,0)$. Put $H=(4,-1,8)$, $G=2H$ and let $K=(4,-1,0)$ be the foot of $H$. The foot of $G$ is $L=2K$. In the base plane the two feet of $K$ are $C=(4,0)$ and $B=(24/25,32/25)$. Both lie on the forward rays, since $AC=4$ and $\overrightarrow{AB}=\tfrac{8}{5}(3/5,4/5)$. Translate $A,B,C,H,K$ to $D,E,F,M,N$ to supply the second figure, with $DM=AH=9$.
\begin{center}
\begin{tikzpicture}[scale=1.14,line cap=round]
\coordinate (A) at (0,0);\coordinate (C) at (4,0);\coordinate (B) at (.96,1.28);\coordinate (K) at (4,-1);
\draw[ink,thick] (1.35,1.8)--(A)--(4.4,0);
\draw[sea,thick] (B)--(K)--(C);\draw[ink,dashed] (A)--(K);
\draw[rust,very thick] (B)--(C);
\draw[sea] (3.81,0)--(3.81,-.19)--(4,-.19);
\draw[sea] (.84,1.12)--(1,1)--(1.12,1.16);
\draw[rust,thick] (C) ++(157.166:.58) arc (157.166:270:.58);
\draw[ink] (C) ++(157.166:.96) arc (157.166:180:.96);
\foreach \p/\dir in {A/left,B/above left,C/above,K/below} {\fill[ink] (\p) circle (1.5pt) node[\dir] {$\p$};}
\node[anchor=west,align=left,text=ink] at (5,.48) {$\overrightarrow{CA}\cdot\overrightarrow{CK}=0$\\[5pt]$\overrightarrow{CB}\cdot\overrightarrow{CK}=-32/25$\\[6pt]$\angle ACB=\arctan(8/19)$\\[5pt]\textcolor{rust}{$\angle BCK\approx112.83^\circ$}};
\end{tikzpicture}
\end{center}
The three face-angle cosines are $3/5,4/9,8/45$. At $C$, however, the ray $CA$ lies between $CB$ and $CK$. Since $\overrightarrow{CB}=(-76,32)/25$, the angle $\angle ACB$ has tangent $8/19$. Thus
\[
 \angle BCK=\tfrac{\pi}{2}+\angle ACB\approx112.83^\circ,
 \qquad \tfrac{\pi}{2}-\angle ACB\approx67.17^\circ.
\]
At $B$ the failure is stronger. Since $\angle ABK$ and $\angle ACK$ are right, $A,B,C,K$ lie on the circle of diameter $AK$. Points $A$ and $B$ lie on the same side of $CK$, so $\angle CBK=\angle CAK=\arctan(1/4)$. The ray $BK$ lies inside $\angle ABC$ (indeed $\overrightarrow{BK}=\tfrac{19}{32}\overrightarrow{BA}+\tfrac{19}{16}\overrightarrow{BC}$). Thus
\[
 \angle ABC=\tfrac{\pi}{2}+\arctan(1/4)\approx104.04^\circ.
\]
Subtracting this angle from a right angle would give a negative answer. The corresponding angles still agree in the two copies. What fails is their description as remainders.
\section{A single sign controls two arguments}
Use orthonormal coordinates with the first base edge along $U=(1,0,0)$ and the other along $V=(c,s,0)$, where $c^2+s^2=1$ and $s>0$. Let $W=(x,y,z)$ be a unit elevated ray, $z>0$, with projection $K=(x,y,0)$. Write
\[
 q=V\cdot W=cx+sy,\qquad C=xU,\qquad B=qV.
\]
Thus $q-cx=sy$ encodes the side of the first line on which $K$ falls. Direct multiplication gives
\begin{equation}
 \overrightarrow{CB}\cdot\overrightarrow{CK}=q(q-cx),\qquad
 \overrightarrow{CB}\cdot\overrightarrow{CA}=x(x-cq). 
\end{equation}
For $x,q>0$ and $y<0$, the first expression is negative. This gives an open set of failures of (1). An instruction to extend a base side when a foot lies behind the vertex cannot handle these examples. Neither foot is behind the vertex.
\minor{XI.35 and its corollary}
Align the base rays of the two figures. Corresponding face angles determine $x$ and $q$. Hence $y=(q-cx)/s$ is fixed with its sign, and $z^2=1-x^2-y^2$ is fixed. This proves equal inclinations and, for equal edge lengths, equal heights. Equivalently, the perpendiculars through the two matched feet have a unique intersection. If $K=A$, the projected ray is undefined, but the line is normal and the height conclusion remains immediate.
\minor{XI.26 and the choice of a half-plane}
In XI.26 align $DE$ with $U$ and $DC$ with $V$. The construction copies the length of the projection and the ordinary angle it makes with $DE$, then restores the height. The first two data give $x$ and $|y|$. When $y\ne0$ the two candidates are
\[
 W_+=(x,|y|,z),\quad W_-=(x,-|y|,z),\qquad
 V\cdot W_{\pm}=cx\pm s|y|.
\]
Their angles to $V$ differ. Reflecting the entire figure would preserve all face angles. Here the base rays stay fixed. A diagram can signal the intended choice, so the objection concerns what the unsigned data alone imply.
\begin{center}
\begin{tikzpicture}[scale=1.08]
\draw[ink,thick,-{Stealth}] (0,0)--(4.7,0)node[right]{$U$};
\draw[ink,thick,-{Stealth}] (0,0)--(1.18,1.573)node[above]{$V$};
\draw[sea,very thick](0,0)--(4,-1)node[right]{$K_-$};
\draw[rust,very thick](0,0)--(4,1)node[right]{$K_+$};
\draw[densely dashed] (4,1)--(4,-1);
\draw[rust] (0:1.5) arc (0:14.036:1.5);
\draw[sea] (0:1.5) arc (0:-14.036:1.5);
\node[align=left,anchor=west] at (5.6,.18) {Same projected length\\and same unsigned angle.\\[5pt]Only $K_-$ copies the input\\from Section~1.};
\end{tikzpicture}
\end{center}
\textbf{Repair.} Place the projected ray on the same side of the first line as the second ray precisely when that relation holds in the original. For a projection on the line preserve its direction. For a zero projection copy the normal directly. Choose the side of the base plane consistently if orientation is prescribed.
\section{What the wrong choice produces in XI.27}
XI.27 begins by constructing an equal solid angle with corresponding face angles matched~\cite{b1}. Apply the unsigned construction of XI.26 to the example of Section~1. Use unit edges and set
\[
 U=(1,0,0),\qquad V=(3,4,0)/5,\qquad W_\pm=(4,\pm1,8)/9.
\]
The intended edge is $W_-$. Both candidates have three acute face angles.
\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
 & Intended $W_-$ & Alternative $W_+$\\ \midrule
$U\cdot V$ & $3/5$ & $3/5$\\
$U\cdot W$ & $4/9$ & $4/9$\\
$V\cdot W$ & $8/45$ & $16/45$\\
Angle between $V$ and $W$ & $79.76^\circ$ & $69.17^\circ$\\
Volume & $32/45$ & $32/45$\\
Solid angle in steradians & $2\arctan(8/25)$ & $2\arctan(8/27)$\\ \bottomrule
\end{tabular}
\end{center}
A similarity sends a vertex and its three incident edges to a vertex and its incident edges. After normalization the three directions can only be permuted, acted on by a common orthogonal map and reversed individually by the choice of vertex. Thus the unordered multiset of absolute face cosines is invariant. The alternative has a face with absolute cosine $16/45$, absent from the original. Thus even unlabelled similarity fails. The equality of volumes follows from $\det(U,V,W_\pm)=sz$.
\minor{Consequences for XI.27 and XI.36}
The unsigned data alone do not determine the solid demanded by XI.27. The proposition itself is an existence problem. Choosing the correct side and multiplying all three edges by the prescribed positive scale factor produces the requested solid.
 
XI.36 invokes the height corollary of XI.35. In coordinates, with the same unit directions and lengths $a,b,d$ satisfying $ad=b^2$, the volume identity reads
\[
 |\det(aU,dV,bW)|=adb\,sz=b^3sz=|\det(bU,bV,bW)|.
\]
This also explains why a volume comparison cannot detect the wrong side. The sign of $y$ drops out of the determinant.
\minor{Measuring the discrepancy}
We use a modern numerical measure separate from Euclid's congruence question. From here on $x,y,z,c,s$ are positive, $W_\pm=(x,\pm y,z)$ and $q_\pm=cx\pm sy$. For unit directions the formula of van Oosterom and Strackee~\cite{b3} gives
\begin{equation}
 D_\pm=1+c+x+q_\pm,\qquad
 \om_\pm=2\arctan\!\left(\frac{sz}{D_\pm}\right). 
\end{equation}
Here $sz$ is the absolute determinant. Since $q_->-1$ and $q_+>q_-$, both denominators are positive and $0<\om_+<\om_-$. On the unit sphere these are areas of triangles sharing two side lengths $\arccos c,\arccos x$. Their included angles at $U$ are supplementary, since the components perpendicular to $U$ have dot products $\pm sy$.
\section{A sharp bound for the two placements}
\begin{thm}
Let $U,V,W_\pm$ be the unit directions in (3), with $c,s,x,y,z>0$. If $0\le m<1$ and $q_-\ge m$, then
\begin{equation}
 1<\frac{\om_-}{\om_+}<\sqrt{\frac{2}{1+m}}.
\end{equation}
The upper bound is the supremum even for $q_->m$. In particular it is $\sqrt2$ when both corners have acute face angles. If only the input $W_+$ must have acute face angles, the ratio is unbounded. This reverses the input choice of Section~3. In fact $\om_+$ can tend to zero while $\om_-$ tends to $\pi$.
\end{thm}

\begin{proof}
For $k>1$ and $u>0$ we have $\arctan(ku)<k\arctan u$, since the difference $k\arctan u-\arctan(ku)$ vanishes at zero and has positive derivative for $u>0$. With $k=D_+/D_-$ and $u=sz/D_+$ this yields $\om_-/\om_+<D_+/D_-$.

Put $p=c+x$, $v=q_+$ and $r=\sqrt{(1+m)/2}$. We have $v\le1$ by Cauchy--Schwarz. The inequalities
\[
 0<m+v\le q_-+v=2cx\le p^2/2,\qquad m+v\le 1+m=2r^2
\]
give $m+v\le rp$ on multiplication. Hence
\[
\begin{aligned}
 r(D_--rD_+)
 &\ge r(1+m)-r^2(1+v)+(1-r)(m+v)\\
 &=(r^2+r-1)(1-v)\ge0 ,
\end{aligned}
\]
since $1/\sqrt2\le r<1$. This proves (4).

For sharpness fix $0<c<1$, put $s=\sqrt{1-c^2}$ and, for $0<t<1$, take
\begin{equation}
 x=c,\qquad y=s\frac{1-t^2}{1+t^2},\qquad z=s\frac{2t}{1+t^2}. 
\end{equation}
Both $W_+$ and $W_-$ have unit length. Substitution into (3) gives the exact simplification
\begin{equation}
 \frac{\om_+}{2}=\arctan\frac{(1-c)t}{1+ct^2},\qquad
 \frac{\om_-}{2}=\arctan\frac{(1-c)t}{c+t^2}. 
\end{equation}
Divide each expression by $t$ and take the right limit at zero. The limits are $1-c$ and $(1-c)/c$, respectively. Hence $\om_-/\om_+\to 1/c$. Taking $c=r$ gives
\[
 q_-=m+\frac{2s^2t^2}{1+t^2}>m.
\]
Thus the ratio approaches the bound in (4) from below. If only $W_+$ must give an acute corner, we may instead choose $c$ arbitrarily small, proving unboundedness.

For the stronger simultaneous limit, set $c=t^2$ in (6). The first argument of $\arctan$ tends to zero and the second is $(1-t^2)/(2t)$. Thus $\om_+\to0$ and $\om_-\to\pi$. \end{proof}

\minor{Interpretation}
With $m=\cos\beta$, condition $q_-\ge m$ bounds both varying face angles by $\beta$. The sharp constant in (4) is $\sec(\beta/2)$, for example $2/\sqrt3$ at $60^\circ$. For each fixed $m$ both solid angles shrink to zero along the sharp family. The theorem concerns pairs with two matched face angles and equal unit-edge volume. Equal volume alone does not impose those matches.
\section{Earlier treatments of exterior projections}
\minor{The Greek text and the diagram}
Euclid does not state (1) as a universal proposition. It expresses what the pictured order licenses in the argument printed by Heiberg~\cite{b1}. In Manders's terminology, the order of the rays is a coexact feature of the diagram, whereas equality of angle measures is exact~\cite{manders}. One can preserve a strict order under small perturbations of a diagram without preserving it across all admissible diagrams. The example in Section~1 lies in another such region.

Avigad, Dean and Mumma distinguish reading a relation from a diagram from reasoning by cases~\cite{adm}. Here a change of case changes the operation from subtraction to addition at $C$. The diagrammatic interpretation is consistent with the role of lettering and figures discussed by Netz~\cite{netz}. For the deductive organization of the \emph{Elements} and the stereometric books see Mueller~\cite{mueller} and Vitrac~\cite{vitrac}.

At XI.26 Heath abbreviates the last face-angle comparison. Perseus marks a longer subtraction argument as deleted. Our objection to the unsigned instructions is independent of that passage. The scholia in Heiberg, vol.~V, pp.~611--613, give no explicit solution of this side choice~\cite{b1}.
\minor{Two Arabic recensions}
In the recension of Na\d{s}\={\i}r al-D\={\i}n \tusi~\cite{b4,b5}, the note after XI.26 lists positions between the sides, on a side, at the vertex and outside, then says that the construction does not vary. The note after XI.35 again allows an exterior foot and prescribes an analogous proof. The Tehran manuscript and Ottoman printing preserve both notes.

The distinct Rome recension of 1594, conventionally called \pseudo, treats the exterior case at XI.26, pp.~345--346. At XI.35, pp.~360--361, it associates an exterior fall with producing one or both sides~\cite{b6}. In Section~1 neither side needs extending to locate the feet. Drawing an extension would still leave the order of the rays at $C$ to be checked.
\minor{Later commentators}
Simson questions congruence from equal face angles in XI.26. Our ambiguity arises earlier. Legendre superposes perpendiculars for an opposite-side projection in a related dihedral-angle proof~\cite{b7,b8}. Agostini links this method to XI.35 in 1935~\cite{b9}. Palam\`a reports Agostini's earlier conjecture about the original placement of XI.35~\cite{b10,b11}.

\minor{Scope of the example}
The exterior case was known. The point of Section~1 is that even three acute face angles, with both feet on the forward rays, do not justify either complementary-angle inference in Heath's step~5~\cite{b2}. We found no earlier example exhibiting both failures under these restrictions in the texts examined. A diagram that fixes the same order of rays would suffice as a precedent. We have only indirect evidence for Agostini's 1928 note~\cite{b9,b10,b11} and make no claim of historical priority for the omitted case.

The classical identities in \cite{b12} give (3) by division. We found no earlier sharp comparison (4) in the sources examined. A companion paper~\cite{cones} treats obtuse caps and higher dimensions.
\section*{Formal verification}
\begin{center}\small\ttfamily\detokenize{The_Subtraction_in_Euclid_XI.35_Is_False_in_General_Lean.zip}\end{center}
\noindent The accompanying archive is deposited with this paper under \href{https://doi.org/10.5281/zenodo.25693394}{10.5281/zenodo.25693394}. It includes the Lean~4.37.1 project and a historical source register. In the \tm{Euclid} namespace, \tm{unrestricted\_subtraction\_false} and \tm{example\_addition} check the failure at $C$. The theorem \tm{secondRemainder} checks both angles at $B$ and the impossible subtraction. Theorem \tm{circleAndOrder} checks concyclicity, the ray order by the displayed vector identity and the chord-angle equality in coordinates. Theorem \tm{noSignedMatch} rules out every permutation and reversal of the three edge directions. The proofs also check the heights, determinants and limits. Theorems \tm{cap\_bound} and \tm{cap\_sharp} prove the general bound and sharpness. Theorem \tm{solidArea} identifies (3) with spherical area via the integral proof in the companion project.

The Lean statements use aligned coordinates and represent changes of vertex and labelling by signed permutations of edge directions. The textual interpretation, the synthetic argument as a Euclidean construction and the rounded decimals are outside the formalization.
\section*{Use of AI tools}
The author directed the research. Claude suggested examining the second subtraction and shortening the estimate. Gemini reviewed the exposition and the historical framing. OpenAI tools assisted with proof development, translation, literature searches, Lean formalization and drafting.

\end{document}